\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.92in,centering,
  headheight=14pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{booktabs,tikz}
\definecolor{ink}{RGB}{25,53,85}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=ink,
  pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Leakage-free braids on six Fibonacci anyons},
  pdfauthor={Kachon Ng},
  pdfsubject={Two-qubit gates and braid group representations in topological quantum computing},
  pdfkeywords={Topological quantum computing, Fibonacci anyons, leakage-free braiding,
    two-qubit entangling gates, braid group representations, mapping class groups}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\U}{\mathrm U}
\newcommand{\PB}{\mathrm{PB}}
\newcommand{\Mbar}{\overline M}
\newcommand{\brho}{\bar\rho}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cV}{\mathcal V}
\newcommand{\cU}{\mathcal U}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\disk}{\mathbb D}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\mat}{mat}
\DeclareMathOperator{\Pic}{Pic}
\allowdisplaybreaks[1]
\title{Leakage-free braids on six Fibonacci anyons}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}
\date{}

\begin{document}

\begin{abstract}
We prove that no finite braid realizes a leakage-free entangling gate
on the standard two-qubit code for six Fibonacci anyons. This answers
a question that Cui et al.\ identified as open in 2019. The code
consists of states of total vacuum charge in which each of two fixed
triples has nontrivial charge. Every braid that returns the code to
itself acts on it by single-qubit gates and a possible swap, even if
intermediate states leave the code. On the full fusion space, such a
braid agrees up to phase with braids within the triples followed by
a possible half-twist exchanging them.
On the pure mapping class group of the sphere with six Fibonacci
labels, the projective kernel is normally generated by fifth powers
of Dehn twists about essential curves. For a Galois conjugate, the
period map to the positive lines of a form of signature \((2,3)\)
properly embeds the universal cover of the orbifold obtained by taking
fifth roots along the boundary of \(\overline{M}_{0,6}\). The inverse image
of the code hyperplane is a single lift of the divisor separating
the triples. This lift maps onto a bidisk of product lines.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

Four of the five fusion basis states of six Fibonacci anyons with
total vacuum charge encode two qubits. A braid may transfer amplitude
to the fifth state and later return it to the code. Can a finite braid
entangle the qubits while returning \emph{every} encoded input to the code?

In their 2019 paper, Cui, Tian, Vasquez, Wang and Wong
\cite[\S\S1 and~2.3]{Cui} stated this as an open problem.
Theorem~\ref{thm:gates} gives a negative answer. As in their
formulation, we allow neither ancillary anyons nor measurements.

The Fibonacci anyon \(\tau\) satisfies the fusion rule
\(\tau\boxtimes\tau=\one\oplus\tau\), where \(\one\) is the vacuum.
We take \(\tau\) to be the spin-one simple module of
\(L_3(\mathfrak{sl}_2)\). Write
\[
 H=\Hom(\one,\tau^{\boxtimes 6}),\qquad
 V_\tau=\Hom(\tau,\tau^{\boxtimes 3}),\qquad
 \rho:B_6\longrightarrow\U(H)
\]
for the fusion space, the single-qubit space and the braid
representation on \(H\). Since
\(\tau^{\boxtimes3}=\one\oplus 2\tau\), the multiplicity spaces for
the two possible triple charges have dimensions one and two.
Fusing \(123\) and \(456\) separately gives the orthogonal decomposition
\[
 H=\C e\oplus C,\qquad C=V_\tau\otimes V_\tau\simeq\C^2\otimes\C^2 .
\]
Both triples have charge \(\one\) on the line \(\C e\) and
charge \(\tau\) on the code \(C\). We fix a unit vector \(e\), write
\(P\) for the orthogonal projection onto \(C\), and let \(S\) be the
swap in the chosen qubit bases. A gate on \(C\) is entangling if it
takes some product vector to a nonproduct vector.

A braid \(b\) is \emph{leakage-free} if
\((I-P)\rho(b)P=0\). This is equivalent to preservation of \(C\)
and, by unitarity, to preservation of \(\C e\).

\begin{theorem}\label{thm:gates}
Each leakage-free braid \(b\) admits \(A,B\in\U(2)\) and
\(\epsilon\in\{0,1\}\) such that
\[
                 \rho(b)|_C=(A\otimes B)S^\epsilon .
\]
In particular, no such braid entangles the two qubits.
\end{theorem}

The projective image of the pure braid group \(\PB_6\subset B_6\) is dense
in \(\mathrm{PU}(H)\) by \cite[Theorem~6.2]{FLW} for six spin-one
labels on the sphere. Boundary twists act by scalars, and pure
disk braids surject onto the pure mapping class group
(Section~\ref{sec:cover}). Thus braids can approximate any
code-preserving entangler on \(H\) arbitrarily closely up to phase.
For each such target, every sufficiently close braid approximation
must leak, since the set of all \((A\otimes B)S^\epsilon\) in
Theorem~\ref{thm:gates} is compact and invariant under phases.

\subsection*{The stabilizer and the kernel}
Let \(\sigma_1,\ldots,\sigma_5\) be the standard generators of \(B_6\).
We call braids in \(\langle\sigma_1,\sigma_2,\sigma_4,\sigma_5\rangle\)
\emph{local}. Put
\[
 \Delta=\sigma_1(\sigma_2\sigma_1)\cdots(\sigma_5\cdots\sigma_1),
 \qquad \Lambda=\langle\sigma_1,\sigma_2,\sigma_4,\sigma_5,\Delta\rangle .
\]
The half-twist \(\Delta\) exchanges the triples. Let \(\brho\)
denote the projectivization of \(\rho\) on \(H\).

\begin{theorem}\label{thm:stabilizer}
The subgroup of leakage-free braids is
\[
              \Stab_{B_6}(C)=\Lambda\ker\brho .
\]
Thus every such braid agrees on \(H\), up to a common phase, with
a local braid followed by at most one half-twist.
\end{theorem}

In the standard ribbon normalization even the common phase
can be realized by a power of the full twist
(Corollary~\ref{cor:scalar}).

The kernel has a topological description. Write \(M_{0,6}\) for
the moduli space of six ordered points on the projective line, and
\(\Mbar_{0,6}\) for its stable compactification. Viewing a pure disk
braid as a motion on the sphere modulo projective transformations
gives a homomorphism \(\PB_6\to\pi_1(M_{0,6})\). The target is the
pure mapping class group of the six-pointed sphere. A meridian
about a boundary divisor represents a Dehn twist about the curve
pinched there. Write \(\mathcal R\) for the normal subgroup of
\(\pi_1(M_{0,6})\) generated by the fifth powers of these meridians.
Let \(X_6\) be the compact orbifold obtained by taking independent
fifth roots along the boundary divisors.

\begin{theorem}\label{thm:kernel}
The projective kernel is pure and satisfies
\[
 \ker\brho
   =\ker\!\left(\PB_6\longrightarrow
      \pi_1(M_{0,6})/\mathcal R\right).
\]
The induced projective representation of
\(\pi_1^{\mathrm{orb}}(X_6)=\pi_1(M_{0,6})/\mathcal R\) is faithful.
The orbifold universal cover of \(X_6\) is contractible.
\end{theorem}

In particular, for the pure mapping class group of the sphere with
six points all labeled by \(\tau\), the projective kernel is normally
generated by fifth powers of Dehn twists about essential curves.
This answers the projective analogue of Masbaum's question
\cite[pp.~1202--1203]{Masbaum} for this labeled sphere at \(p=5\)
in his notation.

\subsection*{Previous work}
Ainsworth and Slingerland \cite[\S3.3]{AS} asked which braids preserve
a given code. Rowell and Wang \cite[\S5.5.1]{RW} discussed leakage-free
entangling gates. For the six-anyon code, Cui et al.~\cite[Theorem~3.3]{Cui}
found a subgroup of leakage-free braids whose gates are all non-entangling.
The generator they add to \(\Lambda\) acts projectively as a local braid
(Appendix~\ref{sec:short}). Thus in the standard ribbon normalization
their subgroup and the full stabilizer have the same image on \(H\)
(Theorem~\ref{thm:stabilizer} and Corollary~\ref{cor:scalar}).

Cui et al.~\cite[Theorem~4.6]{Cui} also constructed a sequence of braid
matrices converging to a leakage-free entangler. Fedin and Morozov
\cite[Lemma~3.2]{FM} bounded nonzero leakage from below for positive
words. The exact entangler of Bigelow and Levaillant
\cite[Theorem~1.2]{BL} uses charge measurements and fusion in addition
to braiding.

Deroin and Marché \cite[\S1.4]{DM} obtained complex hyperbolic
uniformizations from Fibonacci monodromy for four and five marked
points. Eyssidieux and Funar \cite[Theorem~1.1]{EF} state a
uniformizability theorem for a family of orbifolds including \(X_6\).
At six points the domain of positive lines has complex dimension
four, whereas \(X_6\) has dimension three. Our geometric results
describe the hypersurface that occurs in this case.

\subsection*{Geometry of the code}
For a suitable Galois conjugate of \(\rho\), the period map properly
embeds the orbifold universal cover of \(X_6\) into the space of
positive lines for a Hermitian form of signature \((2,3)\)
(Proposition~\ref{prop:cover}). The inverse image of the conjugate
code hyperplane is one connected component of the lift of the divisor
\(123\mid456\) (Proposition~\ref{prop:section}). This component maps
biholomorphically onto a bidisk in the quadric of product lines
(Proposition~\ref{prop:quadric}).

\subsection*{Proof strategy}
Place the six markings in order on the real line and draw a circle
around the first three. Pinching this circle gives two four-pointed
spheres, with the node supplying the fourth point on each.
The partition \(123\mid456\) specifies a boundary divisor. The
chosen degeneration singles out one lift of this divisor to the
cover on which the projective monodromy is trivialized. Why should
a pure braid preserving the code preserve this particular lift?

We first reduce to pure braids by a congruence at five. We then
change the embedding of the field of the braid matrices and use
Godfard's theorem on Hodge structures on conformal blocks
\cite{Hodge}. The highest Hodge line defines a period map \(f\)
on the cover. Along the chosen lift this line lies in the code
hyperplane, which is orthogonal to a negative line.

The key point is that the differential of \(f\) spans a negative
three-plane everywhere, exhausting the negative index. We prove
this at one trivalent curve and exclude a rank drop elsewhere by
computing the class of the determinant line on two boundary curves.
Compactness of \(X_6\) gives completeness of the induced metric.
The horizontal lifting argument of Section~\ref{sec:geometry}
then contracts the cover, proving Theorem~\ref{thm:kernel}
in Section~\ref{sec:cover}.

The same contraction, suitably chosen, preserves the inverse image
of the code hyperplane. The chosen lift is both open and closed in
this connected surface, so it is the entire inverse image. A pure
braid preserving the code must therefore preserve the lift.
Loops near the divisor recover the local braid actions, including
the relative phase of the two channels. This proves
Theorems~\ref{thm:stabilizer} and~\ref{thm:gates} in
Section~\ref{sec:braidproofs}. Section~\ref{sec:product} gives a
direct geometric obstruction to entanglement via the quadric of
product lines.

\section{The braid matrices and two reductions}\label{sec:algebra}

\subsection{Fusion coordinates}
We use column vectors and apply the rightmost factor first. Set
\[
 \varphi=\frac{1+\sqrt5}{2},\qquad r=\varphi^{-1},\qquad
 q=e^{3\pi i/5},\qquad
 F=\begin{pmatrix} r&\sqrt r\\ \sqrt r&-r\end{pmatrix},
 \qquad R=\diag(q^2,q).
\]
These are the ribbon data of the Fibonacci category, realized as
the even part at level three \cite[\S5.3.2]{RSW}. The matrix
\(R\) braids two \(\tau\)'s in the order of channels \(\one,\tau\),
and \(F\) changes the bracketing of three \(\tau\)'s of charge \(\tau\).
The spin-one conformal weight is \(2/5\), so the twist is
\(\theta_\tau=e^{4\pi i/5}=q^{-2}\).
For the conformal-block calculation see Gu, Haghighat and Liu
\cite[\S4.1]{GHL}. Their parameter is \(-q\)
\cite[(4.16)]{GHL} and the second intermediate
basis is in reverse order. With \(J_2\) the coordinate interchange,
their matrices \(\mathcal F\) and \(R_{23}\) are \(FJ_2\) and
\(J_2RJ_2\), respectively
\cite[(4.25), (4.28)--(4.29)]{GHL}, giving \(FRF\) for the second generator.
Reversing all crossings replaces our matrices by their complex
conjugates.

First fuse strands \(1,2\) and strands \(5,6\). Let \(\ket{ij}\)
record these pair charges in that order, with \(0\) denoting
\(\one\) and \(1\) denoting \(\tau\). We choose the orthonormal
fusion basis of \cite[Figs.~3--4, (8)--(12)]{Cui}, ordered as
\[
          e,\quad \ket{00},\quad \ket{01},\quad \ket{10},\quad
          u=\ket{11}.
\]
Thus \(S\ket{ij}=\ket{ji}\). Changing the two qubit bases
independently alters a swap only by local unitary factors.

Let \(w(b)\) be the exponent sum and set
\(\rho_0(b)=q^{-w(b)}\rho(b)\). We obtain
\begin{equation}\label{eq:UV}
 U=q^{-1}R=\diag(q,1),\qquad
 V=FUF=\begin{pmatrix}
   -rq^2&\sqrt r\,q^{-2}\\
   \sqrt r\,q^{-2}&-rq^{-1}
 \end{pmatrix}.
\end{equation}
The local generators in the order
\(\sigma_1,\sigma_2,\sigma_4,\sigma_5\) fix \(e\) under \(\rho_0\) and
act on \(C\) by
\[
          U\otimes I,\qquad V\otimes I,\qquad
          I\otimes V,\qquad I\otimes U.
\]
The middle generator \(D=\rho_0(\sigma_3)\) preserves the outer pair
charges. On \(\ket{00},\ket{01},\ket{10}\) the middle pair is forced
to have charge \(\one,\tau,\tau\), respectively. For outer charges
\(\tau,\tau\) one has the four-\(\tau\) recoupling problem. Thus, after
choosing the phase of \(e\),
\begin{equation}\label{eq:middle}
 D|_{(e,u)}=V,\qquad
 D|_{(\ket{00},\ket{01},\ket{10})}=\diag(q,1,1).
\end{equation}
In particular, one middle crossing, even with arbitrary local braids
on both sides, necessarily leaks. Appendix~\ref{sec:short} treats
two crossings.

We will need the full twist \(T=(\sigma_1\sigma_2)^3\) on the first
triple and the half-twist on all six strands. Their normalized actions are
\begin{equation}\label{eq:twists}
 \rho_0(T)=1\oplus q^{-2}I_4,\qquad
 \rho_0(\Delta)=q(1\oplus S).
\end{equation}
Indeed \(r=-(q+q^{-1})\) and \(q^5=-1\) give
\(UVU=VUV=q^{-1}F\), hence \((UV)^3=q^{-2}I\).
The second formula is \cite[Lemma~3.1]{Cui}, with the normalization
factor \(q^{-15}\). In particular \(\rho(\Delta^2)=q^2 I_5\).
Since \(\Delta\sigma_i\Delta^{-1}=\sigma_{6-i}\), every element
of \(\Lambda\) acts projectively as a local braid followed by at most
one half-twist.

\subsection{A congruence at five}
Write \(k=\Q(q,\sqrt r)\) for the coefficient field.
Let \(K\subset S_6\) be the stabilizer of the unordered partition
\(123\mid456\), and let \(\pi_{\mathrm{perm}}:B_6\to S_6\) record
the permutation of a braid.

\begin{lemma}\label{lem:pure}
If \(b\) is leakage-free, then \(\pi_{\mathrm{perm}}(b)\in K\).
In particular \(b=\lambda b_0\) for some \(\lambda\in\Lambda\)
and some pure leakage-free braid \(b_0\). Moreover
\(\ker\brho\subset\PB_6\).
\end{lemma}

\begin{proof}
The entries of the normalized generators and their inverses are
algebraic integers, since \(q\) is a root of unity,
\(r=-(q+q^{-1})\) and \(F^2=I\).
Reduce modulo a prime of \(k\) above \(5\). Now \(q=-1\) since
\((q+1)^5=0\), and \(r=2\). The generators become involutions, so
the reduction factors through \(S_6\).

The subgroup \(K\) is the permutation image of \(\Lambda\).
It fixes the reduced line of \(e\) by \eqref{eq:twists}, whereas
\((34)\) moves it by the nonzero \(u\)-entry \(\sqrt r\,q^{-2}\)
of \(De\). Every other partition into triples has a unique part
meeting \(123\) in two letters. Permutations within the original
triples act transitively on these choices. Thus
\(S_6=K\sqcup K(34)K\), and \(K\) is exactly the reduced line
stabilizer. Exact line preservation survives reduction because the
reduced matrices are invertible. This proves the first two assertions.

Since \(\ker\brho\) is normal, the permutation of any braid in
the kernel belongs to every conjugate of \(K\). It therefore fixes
every unordered partition into triples. Any two distinct unordered
pairs of letters can be distinguished by such a partition, with one
pair together and the other separated. Thus the permutation fixes every pair and is the
identity.
\end{proof}

\subsection{Changing the embedding}\label{sec:embedding}
Choose an embedding \(\iota:k\hookrightarrow\C\) with
\(\iota(q)=q^3\). Then
\[
 \iota(r)=-\varphi,\qquad \iota(\sqrt r)=\pm i\sqrt\varphi .
\]
We also allow the complex conjugate embedding. In the transported
basis write \(W=E\oplus C_\iota\) for the five-dimensional space with its leakage
line and code, and \(\rho_\iota(b)=\iota(\rho(b))\).
The vanishing of the off-diagonal blocks is
unchanged by \(\iota\). The same holds for proportionality of two
invertible matrices over \(k\), since it amounts to the vanishing
of all \(2\times2\) minors of the array formed by listing their
entries in two columns. We will also use the fact that a polynomial
in vector coordinates with coefficients in \(k\) vanishes identically
if and only if its transform under \(\iota\) does. The Hermitian
form used in the new embedding will come from Hodge theory.

\section{Complete families of positive lines}\label{sec:geometry}

We want a local description near a node to determine a whole
hyperplane section. We project unit vectors to their negative
components and lift the radial contraction horizontally.
Completeness makes the lift global.

Here \(W\) is any complex vector space with a Hermitian form \(h\)
of signature \((p,n)\), \(p,n\ge1\), conjugate-linear in the first
variable. Write \(\PP_+(W)\) for its positive lines. At any such line
\(\ell\), orthogonal projection identifies \(T_\ell\PP(W)\) with
\(\Hom(\ell,\ell^\perp)\).

\begin{proposition}\label{prop:complete}
Let \(Y\) be a connected complex \(n\)-manifold and let
\(f:Y\to\PP_+(W)\) be holomorphic. Suppose that for a unit vector
\(v\in f(y)\) the formula
\begin{equation}\label{eq:metric}
      \norm{\xi}_y^2=-h\bigl(df_y(\xi)v,df_y(\xi)v\bigr)
\end{equation}
defines a complete positive definite metric on \(Y\).
Then \(f\) is a proper embedding and \(Y\) is contractible.
For every negative line \(E_0\) the section
\[
       Z(E_0)=f^{-1}\bigl(\PP(E_0^\perp)\bigr)
\]
is a nonempty contractible smooth complex hypersurface of \(Y\).
\end{proposition}

\begin{proof}
Choose a positive \(p\)-plane \(Q\) and write \(W=Q\oplus B\)
orthogonally, so \(B\) is negative definite. We use \(h\) as the
norm form on \(Q\) and \(-h\) on \(B\).
On the circle bundle of unit vectors
\[
  \cU=\{(y,v): v\in f(y),\ h(v,v)=1\}
\]
consider the projection \(a:\cU\to B\), \(a(y,v)=\pr_Bv\).
Call a tangent vector \((\xi,\dot v)\) horizontal if
\(h(v,\dot v)=0\). Every \(\xi\in T_yY\) has a unique horizontal lift,
since \(h(v,\dot v)\) is purely imaginary and the vertical tangent
is generated by \(iv\). For this lift \(\dot v=df_y(\xi)v\). Hence
\begin{equation}\label{eq:speed}
   \norm{da(\xi,\dot v)}_B^2
     =\norm{\xi}_y^2+\norm{\pr_Q\dot v}_Q^2 .
\end{equation}
Thus \(da\) is injective on the horizontal space \(\cH\). Since
\(\dim_\C Y\) equals the negative index, \(\cH\) and \(B\) both
have real dimension \(2n\), so \(da|_{\cH}\) is bijective.

From any \(u_0=(y_0,v_0)\) lift the segment from \(a(u_0)\) to \(0\)
by solving
\begin{equation}\label{eq:flow}
 \dot u(t)=-\bigl(da_{u(t)}|_{\cH_{u(t)}}\bigr)^{-1}a(u_0),
 \qquad u(0)=u_0 .
\end{equation}
Then \(a(u(t))=(1-t)a(u_0)\). By \eqref{eq:speed} the base path
has speed at most \(\norm{a(u_0)}_B\). Up to time \(1\) it stays in
a compact ball by completeness and Hopf--Rinow. The circle bundle
over that ball is compact, so the solution of
\eqref{eq:flow} extends through time \(1\), depending continuously on \(u_0\).
By uniqueness, multiplying \(v_0\) by a constant phase multiplies the
whole lift by that phase. Projection to \(Y\) thus defines a homotopy
starting at the identity.

The homotopy retracts \(Y\) onto \(Z_Q=f^{-1}(\PP(Q))\), fixing it
pointwise. This set is discrete. In a local unit section the derivative
of \(a\) at a zero equals the horizontal derivative, since vertical
vectors project to zero there. The inverse function theorem applies.
As \(Y\) is connected, \(Z_Q\) is a singleton \(\{y_Q\}\).

Every positive line belongs to some \(Q\), proving injectivity of
\(f\). The speed bound gives \(d(y,y_Q)\le\norm{\pr_Bv}_B\).
For fixed \(Q\) the right side is a continuous function of the
positive line \(f(y)\). Thus the preimage of a compact subset of
\(\PP_+(W)\) is closed and bounded, hence compact. This proves
properness, and a proper injective immersion is an embedding.

Finally take \(Q\subset E_0^\perp\). Now \(E_0\subset B\), and the
segment from any \(a(u_0)\perp E_0\) to zero remains perpendicular
to \(E_0\). The contraction restricts to \(Z(E_0)\). At a point of
this section, \(f(y)^\perp\cap E_0^\perp\) has negative index \(n-1\).
It cannot contain the negative \(n\)-plane \(df_y(T_yY)v\). Thus
\(f\) is transverse to the hyperplane, proving smoothness.
\end{proof}

\section{Conformal blocks and the four-point line}\label{sec:hodge}

\subsection{The orbifolds}
Write \(M_{0,n}\) for the moduli space of smooth spheres with \(n\)
ordered markings and \(\Mbar_{0,n}\) for the moduli space of stable
\(n\)-pointed curves of genus zero. For \(n\ge3\) the latter is smooth
projective of dimension \(n-3\), and its boundary has simple normal
crossings \cite[Introduction and Catalogue, Facts~1--2]{Keel}.
The components correspond to unordered splits with at least two
markings on each side.
A curve with \(k\) nodes has local coordinates consisting of moduli
of the components and \(k\) independent smoothing parameters \(t_j\),
one for each equation \(x_j y_j=t_j\).

Let \(X_n\) be the compact orbifold with coarse space \(\Mbar_{0,n}\)
obtained by adjoining a fifth root at each boundary component.
Its charts have
\begin{equation}\label{eq:roots}
            t_j=s_j^5\qquad (1\le j\le k),
\end{equation}
with \(\mu_5^k\) acting by independent rotations of the \(s_j\),
where \(\mu_5\) is the group of fifth roots of unity. We also use \(\widehat X_n\), where one takes fifth roots of the
tangent lines at the markings. This is a \(\mu_5^n\)-gerbe over \(X_n\).
Locally, the additional finite groups act trivially on the underlying
chart but may act on the fibers of a bundle. For the two-point
contraction use \(\widehat X_2=B\mu_5\), a point with stabilizer
\(\mu_5\). See \cite[Remarks~2.23, 2.26, 2.27]{Hodge}.

Throughout, a rational Chern class on either space over
\(\Mbar_{0,n}\) is identified with a class on the coarse space by
pullback. Locally over a small coarse chart the inverse image has
the homotopy type of the classifying space of a finite stabilizer.
The vanishing of its higher rational cohomology gives the assertion
by the Leray spectral sequence.
A degree on a curve means the pairing of this class with the coarse
curve. Thus extra marking stabilizers introduce no factor in the
degree. A zero of order \(d\) in a parameter \(s\) with \(t=s^5\)
contributes \(d/5\).

\subsection{The Hodge-theoretic input}
We recall precisely the part of Godfard's theorem that we use.
Start with the ribbon fusion subcategory generated by \(\tau\) and
apply \(\iota\) to its tensor and ribbon data. For instance, extend
\(\iota\) to an automorphism of \(\C\) using a transcendence basis
and transport the linear data by scalars. All the structural identities
persist. This operation precedes the construction of the analytic
bundles. The two simple objects are self-dual, and their twists are
\(1\) and a primitive fifth root of unity.

By \cite[Theorem~5.9]{Hodge}, a complex ribbon fusion category
gives a genus-zero modular functor. We take level five since both
twists have fifth power one
\cite[Definition~2.18 and Proposition~2.20]{Hodge}. The geometric
realization \cite[Theorem~2.34 and the paragraph following it]{Hodge}
assigns a flat bundle \(\cV(\vec\lambda)\) on \(\widehat X_n\)
to every list of simple labels \(\vec\lambda\).

\smallskip
\noindent\emph{Disk actions.}
The action of label-preserving disk braids on
\(\Hom(\one,\lambda_1\boxtimes\cdots\boxtimes\lambda_n)\)
is the categorical braid action. Capping the vacuum output gives
the sphere block by vacuum propagation
\cite[Remark~2.8 and Proposition~5.4]{Hodge}. The marking rotations
act by the individual twists up to orientation, hence by scalars of
modulus one. Thus the projective local system descends to \(X_n\).
With six labels \(\tau\) its pullback to pure disk braids is
\([\rho_\iota]\).

\smallskip
\noindent\emph{Factorization.}
In genus zero every node is separating. Fix the auxiliary
two-pointed sphere of \cite[Remark~2.9]{Semi}. The gluing map
\[
 j:\widehat X_{m+1}\times\widehat X_{n+1}
           \longrightarrow\widehat X_{m+n},\qquad m,n\ge2,
\]
joins the last marking on each component
\cite[Proposition~2.28]{Hodge}. Locally \(xy=t\) identifies the
normal line of the new node with the tensor product of the two
branch tangent lines. Their chosen roots supply its fifth root.
At any pre-existing node the family is unchanged near that node,
so the coarse smoothing parameter pulls back to its own parameter
times a unit.

For lists \(\vec\lambda,\vec\nu\) of lengths \(m,n\) there is a
flat isomorphism
\begin{equation}\label{eq:glue}
 j^*\cV(\vec\lambda,\vec\nu)
 \simeq
 \bigoplus_{\alpha=\one,\tau}
 \bigl(\cV(\vec\lambda,\alpha)\boxtimes
       \cV(\vec\nu,\alpha)\bigr)\otimes T_\alpha^\vee .
\end{equation}
Here \(\boxtimes\) between bundles denotes the external tensor
product and \(T_\alpha\) is the fiber of the two-point line
\(\cV(\alpha,\alpha)\) on the fixed sphere. Formula
\eqref{eq:glue} holds on the nodal stratum itself and can be
iterated. A twist about the cut acts by the twist of its label on
each summand, up to orientation and a common scalar
\cite[Remark~2.9]{Hodge}.

Our convention in \eqref{eq:glue} is the separating formula of
\cite[Definitions~2.8 and~2.10]{Semi}, restricted to a point of
the auxiliary factor \(B\mu_5\). Two details matter here.
In \cite[Definition~2.30 and the following paragraph]{Hodge}, the
dual on the two-point factor is omitted and the names of the gluing
axioms are interchanged in the genus-zero specialization. The
topological formulation \cite[(1), Definitions~2.11 and~2.13]{Hodge}
uses the dual and retains separating gluing. This agrees with the
weight rule \cite[Definition~3.11]{Hodge} and the nodal calculation
in \cite[proof of Proposition~3.27]{Hodge}.

\smallskip
\noindent\emph{Hodge compatibility.}
Apply Godfard's theorem \cite[Theorem~3.19]{Hodge} with the
identically zero weight function. The bundles carry polarizable
complex variations of Hodge structure of weight zero. Factorization
\eqref{eq:glue}, permutations of markings and insertion of the
vacuum respect these variations \cite[Definition~3.15]{Hodge}.
Inserting the vacuum pulls back the block under the map forgetting
that marking and stabilizing. In the construction of the
grading \cite[Lemma~6.20, Corollary~6.21 and \S8.1]{Hodge}, a
bundle automorphism rescales the Higgs field on each block.
The logarithms of the moduli of its eigenvalues add on tensor
products and change sign under the inverse transpose, accounting
for the subtraction of the two-point bidegree in \eqref{eq:glue}.
We choose a polarization on each block separately, without assuming
compatibility of the forms under gluing.

\subsection{Types and the period line}
We spell out the conventions of \cite[Definition~3.1]{Hodge}.
Write \(\cV^p\) for the smooth summand of bidegree \((p,-p)\),
called \emph{type} \(p\). The indices may be rational. The splitting
is orthogonal for a flat Hermitian form, the polarization. Its
restriction to each type is definite, with opposite signs at types
differing by one. By Griffiths transversality the flat connection
can lower the type by one in bidegree \((1,0)\) and raise it by one
in bidegree \((0,1)\). In particular
\(F^p\cV=\bigoplus_{p'\ge p}\cV^{p'}\) is a holomorphic subbundle.
Put \(\operatorname{gr}^p\cV=F^p\cV/F^{>p}\cV\).

When the highest type \(p\) has rank one it defines a holomorphic
map to projective space in flat coordinates, the \emph{period line}.
Differentiating a local holomorphic generator modulo the line itself
gives, by transversality, a holomorphic bundle map
\[
  TX_n\longrightarrow
    \Hom\bigl(\operatorname{gr}^{p}\cV,
              \operatorname{gr}^{p-1}\cV\bigr).
\]
The Hodge splitting identifies the graded pieces smoothly with the
type subspaces. The tangent bundle pulls back unchanged under the
marking gerbe, and these Hom bundles descend to \(X_n\), since the
marking scalars cancel.

Types add under tensor products and change sign on passing to
duals \cite[Definition~3.7]{Hodge}. We may shift them by a fixed
constant for each marking labeled \(\tau\)
\cite[Proposition~3.18]{Hodge}. If \(T_\tau\) has type \(c\), reindex
type \(p\) as \(p-mc/2\) on a block with \(m\) such markings. This
is the shift \(\delta(\tau)=(c/2,-c/2)\) in Godfard's convention.
The shifts at the two extra markings of a cut cancel the shift on
the dual line in \eqref{eq:glue}. The two-point lines and their
duals now have type zero and vanishing rational first Chern class.

Call a triple of labels admissible if its block is nonzero.
The fusion rule makes each such block a line. Vacuum propagation
gives type zero for \((\one,\one,\one)\) and \((\one,\tau,\tau)\).
Write \(a\) for the type of \((\tau,\tau,\tau)\), the only other
admissible triple up to permutation. Since each Hodge summand has
locally constant rank and \(\widehat X_n\) is connected, we can
compute all types and multiplicities by iterating \eqref{eq:glue}
at a single trivalent curve.

\subsection{Four points}
The block \(\cV(\tau,\tau,\tau,\tau)\) has rank two. At each
of the three boundary points its vacuum and \(\tau\) channels
have types \(0\) and \(2a\), respectively, by \eqref{eq:glue}.

\begin{proposition}\label{prop:four}
Up to complex conjugation of \(\iota\), we have \(a=1/2\).
The upper and lower graded lines \(L_4,N_4\) on \(\widehat X_4\)
have respective degrees \(1/5,-1/5\). The period differential
\[
       T X_4\longrightarrow\Hom(L_4,N_4)
\]
is an isomorphism everywhere.
\end{proposition}

\begin{proof}
The pure four-point monodromy contains, up to phases, the two
adjacent double exchanges \(A_0=\iota(U^2)\) and \(F'A_0F'\), where
\[
       F'=\iota(F)=
       \begin{pmatrix}-\varphi&b\\b&\varphi\end{pmatrix},
       \qquad b=\pm i\sqrt\varphi .
\]
The eigenlines of \(A_0\) are the coordinate lines and those of
\(F'A_0F'\) are the columns of \(F'\), proving irreducibility.
A positive invariant form would be diagonal with entries \(c,d>0\)
and would make these columns orthogonal. Their pairing is
\(-\varphi b(c+d)\ne0\).

A single type would give a definite invariant form. For distinct
nonadjacent types, transversality would make both lines parallel.
Thus \(2a=\pm1\). To change its sign, conjugate the flat bundle
and assign the conjugate of the old \((-p,p)\)-part to \((p,-p)\).
This preserves transversality since conjugation interchanges the
\((1,0)\) and \((0,1)\) parts of the connection. Applied to the
whole functor, it respects gluing and replaces \(\iota\) by
\(\overline\iota\). Hence we take \(a=1/2\).

Choose the sign positive on \(L_4\). In flat coordinates of
signature \((1,1)\), the line is locally spanned by \((1,z)\)
with \(z\) holomorphic and \(|z|<1\). Its first Chern form is
\[
 -\frac{i}{2\pi}\partial\bar\partial\log(1-|z|^2)
 =\frac{i}{2\pi}\frac{dz\wedge d\bar z}{(1-|z|^2)^2}.
\]
The form is invariant under marking rotations. Its integral on
\(X_4\) is the coarse degree by Chern--Weil applied to the pullback
of a descended power of \(L_4\), after division by the exponent.
Irreducibility excludes a parallel line, so \(dz\) is nonzero
somewhere. Hence \(\ell_4=\deg L_4>0\) and \(\deg N_4=-\ell_4\)
by flatness of the total bundle.

Since \(X_4\) is a sphere with three points of order five,
\(\deg K_{X_4}=-2+3(4/5)=2/5\). The period differential is a
nonzero section of \(K_{X_4}\otimes\Hom(L_4,N_4)\), so its zero
divisor has degree \(2/5-2\ell_4<2/5\). An ordinary zero contributes
at least one. An orbifold zero contributes at least \(1/5\) and by
permutation symmetry would occur at all three points. Both are
impossible. Thus the differential is nowhere zero and \(\ell_4=1/5\).
\end{proof}

\section{Maximal rank on the six-point orbifold}\label{sec:rank}

Set \(M=\Mbar_{0,6}\), \(X=X_6\), with all six labels \(\tau\).
In the first tree of Figure~\ref{fig:trees}, three tails carrying
two markings each meet a central component. By \eqref{eq:glue}
each admissible labeling of the three internal edges gives a line
whose type is half the number of vertices with three \(\tau\) labels.
Thus
\[
 \begin{array}{lccc}
 \toprule
 \text{edge labels up to permutation}
   &(\tau,\tau,\tau)&(\one,\tau,\tau)&(\one,\one,\one)\\
 \midrule
 \text{multiplicity}&1&3&1\\
 \text{type}&2&1&0\\
 \bottomrule
 \end{array}
\]
Write \(L,J,N\) for the graded bundles of types \(2,1,0\) on
\(\widehat X_6\). The bundle \(\Hom(L,J)\) descends to \(X\).
Choose the polarization \(h\) positive on \(L\). Its signs are
\(+,-,+\), so \(W\) has signature \((2,3)\), with the opposite
overall sign to that of \cite[p.~4]{DM}.

\begin{theorem}\label{thm:rank}
The differential of the six-point period line is an isomorphism
of holomorphic orbifold bundles
\begin{equation}\label{eq:theta}
            \Theta:TX\longrightarrow\Hom(L,J).
\end{equation}
\end{theorem}

We first show that \(\det\Theta\) is nonzero at one curve with
three nodes. Its zeros, if any, then form an effective divisor.
Two test curves detect every permutation-invariant divisor class.
On them we compute the first Chern class of the determinant line
and show that it vanishes.

\subsection{A fiber of full rank}
At the curve with three pair tails, keep two nodes fixed and smooth
the third. Taking labels \(\tau,\tau\) at the fixed nodes gives an
all-\(\tau\) four-point block on the moving component, tensored with
two fixed lines of total type one. This summand contains \(L\).
At the original curve its other line is the middle line obtained by
changing the label of the varying edge to \(\one\).
The splitting along the curve is flat, so the derivative in this
direction is the four-point derivative into that middle line.

This calculation uses the root coordinates on both sides of gluing.
Attaching the two fixed tails leaves the smoothing parameter for
the varying node unchanged up to a unit. If \(s\) and \(s'\) are
the respective roots, then \(s^5=u(s')^5\) for a unit \(u\), and
\(s/s'\) is a unit in local charts. Thus Proposition~\ref{prop:four}
gives a nonzero derivative at the node. The three smoothing axes
form a tangent basis, and their images lie in the three separate
one-dimensional summands of \(J\) in the factorization.
These are simultaneous eigenspaces of the three commuting node
twists, distinguished by the position of the vacuum label. Hence
\eqref{eq:theta} is an isomorphism at this point.

\subsection{Two boundary curves}
Let \(\delta_2,\delta_3\) be the sums of the boundary divisors on \(M\) for
splits of sizes \(2+4\) and \(3+3\), counting each divisor once,
and put \(B=\delta_2+\delta_3\). We use additive notation for divisor classes.
The relation \(dt=5s^4\,ds\) gives
\begin{equation}\label{eq:canonical}
              K_X=K_M+\tfrac45 B .
\end{equation}

Partition the six markings into four groups of sizes \(1,1,1,3\) or
\(1,1,2,2\). Vary a four-pointed sphere. At each nonsingleton group
attach a fixed trivalent tree carrying those markings, and put the
singletons directly on the moving sphere, as in the middle and
right panels of Figure~\ref{fig:trees}. The resulting curves
\(F_{1113},F_{1122}\) are copies of \(\Mbar_{0,4}\), since forgetting
all but one marking in each group recovers the parameter.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.87cm,y=.82cm,line width=.55pt,
  every node/.style={font=\normalsize,inner sep=1.5pt},
  fixed/.style={circle,draw,fill=black,inner sep=0pt,minimum size=3.5pt},
  moving/.style={circle,draw,fill=white,inner sep=0pt,minimum size=6.8pt,
                 line width=.8pt}]
\begin{scope}
 \draw (0,0)--(0,.97) (0,0)--(-1,-.42) (0,0)--(1,-.42);
 \draw (-.72,1.42) node[left]{1}--(0,.97)--(.72,1.42) node[right]{2};
 \draw (-1.74,-.08) node[left]{3}--(-1,-.42)--(-1.18,-1.21) node[below]{4};
 \draw (1.18,-1.21) node[below]{5}--(1,-.42)--(1.74,-.08) node[right]{6};
 \foreach \x/\y in {0/0,0/.97,-1/-.42,1/-.42} \node[fixed] at (\x,\y) {};
 \node at (0,-2.05) {Trivalent curve};
\end{scope}
\begin{scope}[xshift=5.04cm]
 \draw (-1.31,1.04) node[above]{1}--(-.87,.1)--(-1.83,.1) node[left]{2};
 \draw (-1.31,-.84) node[below]{3}--(-.87,.1)--(.22,.1)--(.71,.99) node[above]{4};
 \draw (.22,.1)--(1.08,-.33)--(1.85,.1) node[right]{5};
 \draw (1.08,-.33)--(1.27,-1.2) node[below]{6};
 \node[moving] at (-.87,.1) {};
 \node[fixed] at (.22,.1) {};
 \node[fixed] at (1.08,-.33) {};
 \node at (0,-2.05) {\(F_{1113}\)};
\end{scope}
\begin{scope}[xshift=10.08cm]
 \draw (0,1.11) node[above]{1}--(0,-1.11) node[below]{2};
 \draw (-1.02,0)--(1.02,0);
 \draw (-1.68,.78) node[left]{3}--(-1.02,0)--(-1.68,-.78) node[left]{4};
 \draw (1.68,-.78) node[right]{5}--(1.02,0)--(1.68,.78) node[right]{6};
 \node[moving] at (0,0) {};
 \node[fixed] at (-1.02,0) {};
 \node[fixed] at (1.02,0) {};
 \node at (0,-2.05) {\(F_{1122}\)};
\end{scope}
\end{tikzpicture}
\caption{Dual trees for the rank and degree calculations. A solid
vertex represents a fixed three-pointed component. An open vertex
represents the moving four-pointed component. Contracting the upper
internal edge of the first tree gives the third tree.}
\label{fig:trees}
\end{figure}

\begin{lemma}\label{lem:degrees}
In \(H^2(M,\Q)\) the two extremal Hodge lines satisfy
\[
              5c_1(L)=K_M+B,\qquad 5c_1(N)=K_M .
\]
\end{lemma}

\begin{proof}
We compute the following degrees, with the convention of
Section~\ref{sec:hodge}.
\begin{equation}\label{eq:table}
 \begin{array}{c@{\qquad}rr@{\qquad}rr@{\qquad}rr}
 \toprule
       & \delta_2 & \delta_3 & K_M & K_X & L & N\\
 \midrule
 F_{1113} & 3 & -1 & -1 & 3/5 & 1/5 & -1/5\\
 F_{1122} & -1 & 2 & 0 & 4/5 & 1/5 & 0\\
 \bottomrule
 \end{array}
\end{equation}

Each of the three degenerations of the moving component contributes
one transverse intersection. The smaller sides of the new splits
have sizes \(2,2,2\) for \(F_{1113}\) and \(2,3,3\) for \(F_{1122}\).
Each fixed node incident to the moving component
contributes \(-1\) to its own boundary divisor. Indeed \(xy=t\)
identifies the normal line with the tensor product of the two branch
tangent lines. The moving cotangent line has degree one. To see this,
take the four sections \(0,1,\infty,t\) of
\(\PP^1\times\PP^1\to\PP^1_t\) and blow up their three collisions.
The constant sections have self-intersection \(0-1\), the diagonal
\(2-3\). All four thus have normal degree \(-1\). A node internal
to a fixed tail contributes zero. Each test curve is cut out
transversely by the two divisors of its fixed nodes. By adjunction
the \(K_M\)-degree is \(-2\) plus the number of attachments to the
moving component. This and \eqref{eq:canonical} give the first four
columns.

At a \(3+3\) split, the vacuum channel is a product of two
three-\(\tau\) lines, of total type one. The \(\tau\) channel is
the product of two four-point blocks. Up to the flat two-point
factor its extreme lines are
\begin{equation}\label{eq:extremes}
           L_4\boxtimes L_4,\qquad N_4\boxtimes N_4 .
\end{equation}
Along \(F_{1113}\) one component varies while the other is fixed at
a nodal four-pointed curve. Proposition~\ref{prop:four} therefore
gives \(1/5,-1/5\).

On \(F_{1122}\), assigning \(\tau\) to both attachment edges leaves
a four-point block shifted up one type. Its upper line gives \(L\)
of degree \(1/5\). Two vacuum labels leave a two-point line by
vacuum propagation, giving the flat bottom line \(N\). Each mixed
choice gives a line of type one. These computations take place on
the gluing spaces with the marking data. On coarse spaces the moving
factor maps isomorphically to the test curve, so the degrees need
no further multiplicity.

It remains to see that the two curves suffice. The classes of \(L,N\)
are permutation invariant. A suitable power of each line descends
to \(M\) because the stabilizers are finite of bounded order.
Indeed, after killing the stabilizer character, averaging a local
frame gives an invariant frame nonzero at the center of a chart.
The descended holomorphic line is algebraic by GAGA. Now
\(\Pic(M_{0,6})=0\). Fixing the first three points at \(0,1,\infty\)
identifies \(M_{0,6}\) with a hyperplane complement in affine
three-space. Its coordinate ring is a localization of a polynomial
ring and hence factorial. Trivializing there gives a rational section on \(M\) whose
divisor is supported on the boundary. Averaging the resulting divisor
classes over \(S_6\) shows that the invariant rational Picard group
is spanned by \(\delta_2,\delta_3\). The matrix pairing these classes
with \(F_{1113},F_{1122}\) in \eqref{eq:table} has determinant five.
The asserted identities follow.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
The determinant of \(\Theta\) is a section of the line
\(\cD=K_X\otimes\det\Hom(L,J)\) on \(X\). Flatness of the total
bundle and the Hodge filtration give
\(c_1(L)+c_1(J)+c_1(N)=0\). Hence Lemma~\ref{lem:degrees} gives
\[
 \begin{aligned}
  c_1(\cD)
    &=K_X-4c_1(L)-c_1(N)\\
    &=K_M+\tfrac45B-\tfrac45(K_M+B)-\tfrac15K_M=0 .
 \end{aligned}
\]
The fifth powers of the line and its section descend to \(M\)
by \eqref{eq:roots}. The descended section is nonzero at the curve
with three pair tails. A nonempty zero divisor would have positive
intersection with the square of an ample class, contrary to the
calculation. Thus the determinant never vanishes.
\end{proof}

\section{The projective frame cover}\label{sec:cover}

Take a base configuration in \(M_{0,6}\) with increasing real
coordinates and use the fusion basis to identify its projective
fiber with \(\PP(W)\). Let \(\pi:Y\to X\) be the connected orbifold
cover of continued projective frames. In a chart, a point is represented
by a pair \((x,A)\) modulo the chart group. Here \(A\) identifies
the projective fiber at \(x\) with \(\PP(W)\) by flat transport
to the basepoint. We give
the set of continued frames the discrete topology in flat charts.
Parallel transport \(H_\gamma\) along a path \(\gamma\) continues
\(A\) to \(AH_\gamma^{-1}\). A projective holonomy \(g\),
expressed in the base frame \(A_*\), acts by postcomposition
\(A\mapsto gA\). In particular
each \(g=[\rho_\iota(b)]\) for \(b\in\PB_6\) acts in this way.
The period map in these frames is
\begin{equation}\label{eq:equivariant}
 f:Y\longrightarrow\PP_+(W),\qquad
 f(x,A)=A([L_x]),\qquad f(gy)=g f(y).
\end{equation}
Each projective frame has a linear isometric lift, unique up to
a unit scalar.

\begin{proposition}\label{prop:cover}
The space \(Y\) is a manifold. The map \(f\) is a proper holomorphic
embedding and satisfies the conclusions of
Proposition~\ref{prop:complete}.
\end{proposition}

\begin{proof}
Above an orbifold chart \(U_0/G_0\) centered at a point of \(X\),
the cover is \((U_0\times\mathcal S)/G_0\), with \(\mathcal S\)
the discrete set of continued frames. If an element of \(G_0\)
fixes a frame, it acts trivially on the projective fiber. Equivariance
of the local period line and injectivity of \(\Theta\) then force
its derivative on the chart at the center to be the identity.
The root rotations act faithfully on that tangent space. Thus
\(G_0\) acts freely on \(\mathcal S\), and each orbit gives a copy
of \(U_0\) upstairs.

In a flat frame the line is holomorphic. By Theorem~\ref{thm:rank},
evaluation of its differential on a unit vector of \(L\) maps the
tangent space isomorphically onto the negative three-space of type
one. Formula \eqref{eq:metric} therefore gives a positive metric.
It is the lift of a smooth orbifold metric on \(X\), since the
polarization is flat and the marking rotations are isometries.

Let \(d_X\) denote the length distance on \(X\). Projection is
distance nonincreasing, since in a lifted chart it is a quotient by
a finite group of isometries. A Cauchy sequence in \(Y\) therefore
projects to a Cauchy sequence in \(X\), which converges by compactness.
Choose a chart \(U=U_0/G_0\) about its limit and a neighborhood
\(V_0\) with \(\overline V_0\subset U\). Eventually the projections
lie in \(V_0\). Any path between distinct lifts of \(U\) must
project outside \(U\) at some point, so from above \(V_0\) its
length is at least \(d_X(\overline V_0,X\setminus U)>0\).
The tail of the sequence lies in a single lifted chart over
\(\overline V_0\). The preimage of \(\overline V_0\) in this chart
is compact since \(U_0\to U\) is a finite quotient. Hence the
sequence converges. Apply Proposition~\ref{prop:complete} with
\((p,n)=(2,3)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kernel}]
By the independent root charts, or \cite[Remark~2.23]{Hodge},
\[
 \pi_1^{\mathrm{orb}}(X)
    =\pi_1(M_{0,6})/\mathcal R .
\]
Each normal disk imposes the fifth power of its meridian, and at
an intersection the meridians already commute. In the pure mapping
class group a meridian is a Dehn twist about the pinched circle.
Any two essential circles giving the same split are related by a
pure mapping class, by matching the two pairs of marked disks along
their boundaries. Thus all essential twists occur up to conjugacy
and inversion.

To prove surjectivity of \(\PB_6\to\pi_1(M_{0,6})\), let \(\psi\)
send the first three basepoints to \(0,1,\infty\) by a Möbius
transformation. Configurations meeting \(\psi(\infty)\) have real
codimension two, so we can perturb any based loop of the remaining
points to avoid it. Applying \(\psi^{-1}\) gives a loop of plane
configurations.

An orbifold loop at the smooth basepoint with projective holonomy
\(H_*\) takes \(A_*\) to \(A_*H_*^{-1}\). Its lift closes exactly
when \(H_*=1\). Every closed lift contracts by
Propositions~\ref{prop:cover} and~\ref{prop:complete}, and projecting
the contraction gives an orbifold null-homotopy. Thus \(Y\) is the
contractible universal cover and the holonomy is faithful.
Its pullback to \(\PB_6\) is \([\rho_\iota]\). Being scalar is
unchanged by \(\iota\), and Lemma~\ref{lem:pure} gives purity.
\end{proof}

\begin{remark}\label{rem:discrete}
Although the physical projective image is dense, the projective
image of \(\rho_\iota\) is discrete in the analytic topology.
Indeed, if \(g_j\to1\) in the pure projective image, equivariance
and the embedding \(f\) imply \(g_jy\to y\) for a frame over a
smooth configuration. Its fiber is discrete and the action there
is free, so eventually \(g_j=1\). The full image is a finite
extension of this discrete subgroup and hence is discrete as well.

All five conjugated generators preserve
\(\diag(-1,1,-1,-1,1)\) in our basis. Indeed, \(\iota(F)\) preserves
\(\diag(1,-1)\), and every mixing block in
\eqref{eq:UV}--\eqref{eq:middle} pairs coordinates of opposite signs.
In the notation of \cite[\S2.2]{Kuperberg} the conjugate action is
projectively the Jones action on \({X(6\cdot1,0,t)}\) for
\(t=e^{4\pi i/5}\), up to complex conjugation. Indeed, replacing
color \(2\) by color \(1\) adds six copies of the invertible
color \(3\) in the pointed factor of \(\mathrm{SU}(2)_3\)
\cite[\S5.1]{Cui}. Their vacuum space is one-dimensional, so
they contribute only scalars, also after conjugation. The crossing
eigenvalue ratio is \(-t\) up to inversion, and
\(q=-e^{-2\pi i/5}\) becomes \(q^3=-e^{4\pi i/5}\).

By \cite[Corollary~1.2(4)]{Kuperberg} the projective image is
real Zariski dense in \(\mathrm{PU}(2,3)\). Part~(6) assumes
analytic nondiscreteness. Thus the assertion of analytic density
for the single Fibonacci factor in the proof of
\cite[Theorem~IV.5, p.~045414-9]{Galois} fails in the six-strand
vacuum sector.
\end{remark}

\section{The separating divisor and the stabilizer}\label{sec:separating}

Let \(\cB\subset M\) be the divisor for the split \(123\mid456\),
and let \(\cB^\circ\) be its stratum with just one node.
Write \(p:Y\to M\) for the composite of \(\pi\) with the coarse map.
We will identify a connected component of \(p^{-1}(\cB)\) using the
code hyperplane alone.

\subsection{A frame at the cut}
In the coordinate \(z\) on the sphere take the ordered configuration
\begin{equation}\label{eq:plumbing}
               (0,t,t\lambda,1,2,\mu).
\end{equation}
For the basepoint use \(\lambda=2,\ \mu=3,\ t=1/20\), with its
fusion frame \(y_*\in Y\). This amounts to transport within the
contractible chamber of increasing real configurations.
As \(t\) tends to zero the coordinate \(x=z/t\) on the new
component carries \(0,1,\lambda\) and the node at infinity.
The other component carries \(1,2,\mu\) and the node at zero.
The equation \(z(1/x)=t\) makes \(t\) a smoothing parameter.
Let \(y_\circ\) be the endpoint of the lift from \(y_*\) along
the positive real radius to \(t=0\), and let
\(\widetilde{\cB}\) be the component of \(p^{-1}(\cB)\) through it.

A circuit of \(t\) is the full twist of the first triple, up to
orientation. By \eqref{eq:twists}, its eigenspaces in the
continued frame are \(E\) and \(C_\iota\). They are constant in
flat coordinates along the nearby divisor. Their dimensions one
and four identify them with the vacuum and \(\tau\) channels
by \eqref{eq:glue}. Changing the fifth root of \(t\)
changes the frame by a scalar on each channel. The node twist preserves the
polarization, so these two eigenspaces are orthogonal. By the
\(3+3\) calculation preceding \eqref{eq:extremes}, the vacuum
channel has type one. In particular
\begin{equation}\label{eq:negative}
                h|_E<0,\qquad C_\iota=E^\perp .
\end{equation}

\begin{proposition}\label{prop:section}
The inverse image of the code hyperplane is exactly
\[
    Z=f^{-1}\bigl(\PP(C_\iota)\bigr)=\widetilde{\cB}.
\]
It is a connected smooth complex surface.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:complete} and \eqref{eq:negative} give the
smoothness and connectedness of \(Z\). Near \(y_\circ\) the top
line along the divisor belongs to the \(\tau\) channel by
\eqref{eq:extremes}. The component \(\widetilde{\cB}\) is a closed
smooth complex surface in \(Y\). Indeed in the root charts its reduced
equation is a single coordinate, even at other boundary divisors,
since a given split occurs at most once in a stable tree.
The linear equation of \(\PP(C_\iota)\) therefore holds on all of
\(\widetilde{\cB}\) by the identity theorem. Its inclusion in \(Z\)
is open by equality of dimensions and closed since
\(\widetilde{\cB}\) is closed in \(Y\). Thus it is all of \(Z\).
\end{proof}

\subsection{Holonomy near the divisor}\label{sec:stabilizer}

In the pure projective image, the pointwise stabilizer of
\(\widetilde{\cB}\) is the cyclic group of order five generated by
\([\rho_\iota(T)]\). Indeed, any element fixing the divisor pointwise
fixes \(y_\circ\), whose stabilizer is the image of the single root
group \(\mu_5\) in the chart of Section~\ref{sec:cover}. Conversely,
\([\rho_\iota(T)]\) fixes \(\PP(C_\iota)\) pointwise and therefore
fixes \(Z\) pointwise by equivariance and injectivity of \(f\).

For the setwise stabilizer we move paths slightly off the divisor.
The normal circle then records the relative phase between the two
channels, which would be lost by considering only loops in the
coarse divisor.

At \(t=0\), the family \eqref{eq:plumbing} parameterizes all of
\(\cB^\circ\). For a neighborhood take
\[
 \begin{gathered}
 \lambda\in A_1=\C\setminus\{0,1\},\qquad
 \mu\in A_2=\PP^1\setminus\{0,1,2\},\\
 |t|<\delta(\lambda,\mu)
    =\frac{\min(1,|\mu|)}{2(1+|\lambda|)},
 \end{gathered}
\]
where the numerator is \(1\) at \(\mu=\infty\).
For \(t\ne0\) the six
points are distinct, and normalizing the first, fourth and fifth
to \(0,1,2\) recovers the three parameters. Blowing up \(z=t=0\)
in the family gives the nodal fiber with local equation
\(z(1/x)=t\). Since the two component parameters
are independent there and \(t\) is transverse, this defines an open
neighborhood \(\mathcal A\) of \(\cB^\circ\) in \(M\) meeting no
other boundary divisor. The rescaling
\(w=t/\delta\) gives a homeomorphism
\[
   \mathcal A^*=\mathcal A\setminus\cB^\circ
      \ \cong\ A_1\times A_2\times\{w:0<|w|<1\}.
\]

\begin{lemma}\label{lem:loops}
Every projective holonomy of \(\mathcal A^*\) in the chosen fusion
frame is the action of a pure local braid in the embedding \(\iota\).
\end{lemma}

\begin{proof}
Use the basepoint \((\lambda,\mu,t)=(2,3,1/20)\). A circle in \(t\)
gives \(T\) or its inverse. For the first factor take two based
meridians of \(0,1\) in \(|\lambda|<3\), forming a free basis.
For the second take a free pair about \(1,2\) in \(|\mu-2|<5/4\).
They generate since \(A_2\) is a thrice-punctured sphere with the
third puncture \(0\) outside this disk. In each case fix the other
two parameters. In both
families \(\delta>1/8>1/20\), and \(t/\delta\)
has zero winding along these four loops. Together with the normal
circle they therefore generate \(\pi_1(\mathcal A^*)\).

The first pair moves only the third point, in \(|z|<1/2\). The
second moves only the sixth, in \(|z-2|<5/4\). These are disjoint
disks containing the respective triples. All five loops thus
represent pure local braids.
\end{proof}

\subsection{Proofs of the braid theorems}\label{sec:braidproofs}

\begin{proof}[Proof of Theorem~\ref{thm:stabilizer}]
The inclusion \(\Lambda\ker\brho\subset\Stab_{B_6}(C)\) follows
from the local actions and \eqref{eq:twists}. By Lemma~\ref{lem:pure}, it suffices
to prove the reverse inclusion for a pure leakage-free braid \(b\).
Let \(g=[\rho_\iota(b)]\). By \eqref{eq:equivariant} and
Proposition~\ref{prop:section} we have
\(g\widetilde{\cB}=\widetilde{\cB}\).

Join \(y_\circ\) to \(gy_\circ\) in \(\widetilde{\cB}\) over
\(\cB^\circ\). Such a path exists since the other boundary components
cut out a union of coordinate hypersurfaces locally, which a path
can avoid. More explicitly, cover a path by a finite chain of
polydisks, choose junctions in the overlaps off the hypersurfaces,
and use path connectedness of the complements in the polydisks.
Prepend the radial path from \(y_*\) and append the reverse of its
\(g\)-translate. This gives a path from \(y_*\) to \(gy_*\) in
\(p^{-1}(\mathcal A)\). The same polydisk argument upstairs moves
it off \(p^{-1}(\cB^\circ)\) with endpoints fixed.

Its projection is an ordinary loop in \(\mathcal A^*\) with
holonomy \(H_*\) satisfying \(gA_*=A_*H_*^{-1}\). Thus
\(g=A_*H_*^{-1}A_*^{-1}\) is the inverse holonomy in the chosen
frame. This includes the normal rotation even if \(gy_\circ=y_\circ\).
Lemma~\ref{lem:loops} shows that \(g\) agrees projectively with
a pure local braid on all of \(W\). Proportionality descends to
the physical matrices by the minors test of
Section~\ref{sec:embedding}. This proves the claimed equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gates}]
By Theorem~\ref{thm:stabilizer}, the action on \(H\) agrees up to
a phase with that of a local braid followed by at most one half-twist.
By \eqref{eq:UV} and \eqref{eq:twists}, its restriction to \(C\)
is \(\zeta S^\epsilon(A\otimes B)\) with \(A,B\) unitary and
\(|\zeta|=1\). Since \(S(A\otimes B)=(B\otimes A)S\), we can move
the swap to the right and absorb the phase into the first factor.
\end{proof}

\begin{corollary}\label{cor:scalar}
In the ribbon normalization of Section~\ref{sec:algebra},
\(\Stab_{B_6}(C)=\Lambda\ker\rho\).
\end{corollary}

\begin{proof}
If \(\rho(b)=\lambda I_5\), then \(w(b)\) is even by
Lemma~\ref{lem:pure}. Each generator has determinant \(q^7\), so
\(\lambda^5=q^{7w(b)}\) and \(\lambda^{25}=1\).
But \(\lambda\in k\), with \([k:\Q]\le8\), whereas a primitive
\(25\)th root has degree \(20\). Hence \(\lambda^5=1\).
Every such scalar occurs as a power of
\(\rho(\Delta^2)=q^2 I_5\). Since \(\Delta\in\Lambda\), the result
follows from Theorem~\ref{thm:stabilizer}.
\end{proof}

\section{The product states on the lifted divisor}\label{sec:product}

The identification of the lifted divisor has a geometric consequence
for the two qubits. For \(v\in C_\iota\) write
\(\mat(v)=(v_{ij})_{0\leq i,j\leq1}\) in the transported code
coordinates. The product lines form the Segre quadric
\[
 \cQ=\{[v]\in\PP(C_\iota):\det\mat(v)=0\}.
\]

\begin{proposition}\label{prop:quadric}
The period map carries \(Z\) biholomorphically onto a connected
component of \(\cQ\cap\PP_+(W)\). In the two four-point factors
at the cut this component is the product of the disks of positive
lines.
\end{proposition}

\begin{proof}
At \(y_\circ\) factorization identifies \(C_\iota\) with a tensor
product \(V_1\otimes V_2\) of four-point fibers, after choosing a
nonzero vector of the two-point contraction line. We check first that
its decomposable tensors are exactly the ones in our code coordinates.

The pure braids of the first triple are generated by \(T\) and the
two \(\lambda\)-meridians in Lemma~\ref{lem:loops}. Indeed the
ordered configuration space of three plane points has coordinates
\[
  \left(z_1,z_2-z_1,\frac{z_3-z_1}{z_2-z_1}\right)
   \in\C\times\C^\times\times(\C\setminus\{0,1\}).
\]
The full twist generates the second factor on fundamental groups and
the meridians generate the third. Radial compression gives the same
braid group in the disk \(|z|<1/2\). Keeping \(\mu=3\), shrink \(t\)
to zero along the positive radius for both meridians. Throughout \(\mathcal A\)
the only boundary equation is \(t=0\), so \(s=t^{1/5}\ge0\) lifts
this homotopy with basepoint following the chosen radius. At the
node the coordinates \(1/x,z\) trivialize the two branch tangents
along either loop. We may choose their roots compatibly while
keeping the second pointed component fixed. Thus by \eqref{eq:glue}
the meridians act on \(V_1\) alone up to scalars. Marking rotations
and the normal twist \(T\) are scalar on this channel.

In the transported code coordinates the algebra of these pure braids
is \(M_2(\C)\otimes I\). It contains, up to scalars, the actions of
\(\sigma_1^2,\sigma_2^2\), namely \(A_0\otimes I\) and
\(F'A_0F'\otimes I\) in the notation of
Proposition~\ref{prop:four}. The spectral projections of \(A_0\)
and the two nonzero off-diagonal entries of \(F'A_0F'\) give all
four matrix units. By dimension this algebra is also
\(\End(V_1)\otimes I\) in the gluing coordinates. The dimension
of \((M_2(\C)\otimes I)v\) is twice the tensor rank of \(v\),
since left multiplication lets the two rows vary independently
in the row space of \(\mat(v)\). This characterizes rank one
in both tensor descriptions.

Work in flat coordinates on a small product neighborhood in the
divisor. Let \(h_i\) be the four-point polarizations, positive on
their upper lines. We claim \(h|_{C_\iota}=c(h_1\otimes h_2)\) for
some \(c>0\). Write \(h(u,v)=(h_1\otimes h_2)(u,D_0v)\) on this
summand. The operator \(D_0\) is constant by flatness. Both forms
make the top line orthogonal to the lower types by \eqref{eq:glue},
so \(D_0\) preserves every top line in this neighborhood. Its
eigenvalue there is positive and constant, by continuity and
finiteness of the spectrum.

These lines span \(C_\iota\). Indeed, by \eqref{eq:extremes} they
are products of two independently varying upper lines. Choose
two distinct upper lines in each factor, which is possible by
Proposition~\ref{prop:four}. The four products span the tensor
product. Hence \(D_0=cI\).

The determinant pulls back to a holomorphic section of
\(f^*\mathcal O(2)|_Z\). It vanishes in this neighborhood and
therefore on the connected surface \(Z\). Write
\(\disk_i^\pm\subset\PP(V_i)\) for the positive and negative lines
for \(h_i\). Each is a disk by signature \((1,1)\). The sign on
a product gives
\[
 \cQ\cap\PP_+(W)=
   (\disk_1^+\times\disk_2^+)\ \sqcup\
   (\disk_1^-\times\disk_2^-).
\]
By connectedness and the value at \(y_\circ\), the image \(f(Z)\)
lies in the first component. It is open there by the immersion
property and equality of dimensions. It is closed there because
\(Z\) is closed in \(Y\) and \(f\) is proper into \(\PP_+(W)\).
This proves the assertion.
\end{proof}

There is thus a direct obstruction to entanglement independent
of the stabilizer calculation. For a pure leakage-free braid \(b\)
put \(G=\rho_\iota(b)|_{C_\iota}\). By equivariance \([G]\)
preserves the open subset \(f(Z)\) of \(\cQ\). The polynomial
\[
                \det\mat\bigl(G(x\otimes y)\bigr)
\]
vanishes on the nonempty open set of pairs \((x,y)\) with
\([x\otimes y]\in f(Z)\), hence identically on \(\C^2\times\C^2\).
Its coefficients are integer polynomials in the entries of \(G\),
so the identity also holds for \(\rho(b)|_C\). Thus the physical
braid preserves all product states. The permutation correction of
Lemma~\ref{lem:pure} also preserves them.

\appendix
\section{Braids with two middle crossings}\label{sec:short}

The smallest case in which amplitude can leave the code and return
illustrates the role of the fifth state. It also identifies the
additional generator
\(\Sigma=\sigma_3\sigma_2\sigma_1^2\sigma_2\sigma_3\)
of \cite[Theorem~3.3]{Cui}.

After removing outer local factors, the normalized matrix of a
word with two middle crossings is \(D^s M_0 D^t\), where
\(s,t\in\{1,-1\}\) and \(M_0=\rho_0(m)\) for a local braid \(m\).
Suppose this word preserves \(\C e\). By \eqref{eq:middle} the
\(u\)-coefficient of \(D^te\) is nonzero, and \(D^s\) is invertible
on the complementary span of \(\ket{00},\ket{01},\ket{10}\). Thus
\(M_0u=zu\). Since \(u=\ket{11}\), both factors of
\(M_0|_C\) preserve \(\C\ket1\) and are diagonal by unitarity.
The \(u\)-coefficient of the final vector is
\[
          (V^s)_{21}(V^t)_{11}+(V^s)_{22}(V^t)_{21}z.
\]
Since \(V^{-1}=\overline V\), \eqref{eq:UV} gives the vanishing
condition \(q^{-2s+2t}+q^{-s-2t}z=0\).
Thus the exact leakage test for this word is
\[
                    M_0u=q^{-s-t}u ,
\]
using \(q^{5t}=-1\). Conversely, this condition suffices since
\(M_0\) fixes \(e\) and then preserves the plane spanned by \(e,u\).

For opposite signs a reference solution is \(M_{\mathrm{ref}}=I\).
For \(s=t=1\) take
\(M_{\mathrm{ref}}=\rho_0(\sigma_2\sigma_1^2\sigma_2)\).
From \(UVU=VUV=q^{-1}F\) one gets
\(VU^2V=q^{-2}U^{-2}=\diag(q^6,q^{-2})\).
Substitution into \eqref{eq:middle} gives
\[
    \rho_0(\Sigma)=D M_{\mathrm{ref}}D
       =q^{-6}\bigl(1\oplus(I\otimes R^2)\bigr)
       =q^{-6}\rho_0(T^{-1}\sigma_5^2).
\]
This also follows from \cite[Lemma~3.2]{Cui} and \eqref{eq:twists}.
For \(s=t=-1\) invert the reference solution. In each case
\(M_0M_{\mathrm{ref}}^{-1}\) is diagonal and fixes \(e,u\) pointwise,
so it commutes with \(D\). Factoring it out proves directly that
every leakage-free word with two middle crossings acts locally on
the code. In particular \(\brho(\Sigma)=\brho(T^{-1}\sigma_5^2)\) on the
full projective space.

Finally \(w(\Sigma)=6\) and \(w(T^{-1}\sigma_5^2)=-4\).
Restoring the ribbon normalization and using \eqref{eq:twists} gives
the following identity on \(H\)
\[
       \rho(\Sigma)=q^4\rho(T^{-1}\sigma_5^2)
                   =\rho(\Delta^4T^{-1}\sigma_5^2).
\]

\end{document}